\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Complete Realization and Minimal Size of Higher Compatibility Obstructions},
 pdfsubject={Subdirect products, higher commutators and the minimum number of coordinates},
 pdfkeywords={subdirect product, projection closure, higher commutator, nilpotence, Malcev algebra}}
\newcommand{\runningtitle}{Higher Compatibility Obstructions}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathcal E}
\newcommand{\T}{\mathcal T}
\newcommand{\B}{\mathcal B}
\newcommand{\PP}{\mathcal P}
\newcommand{\Con}{\operatorname{Con}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\sd}{\leq_{\mathrm{sd}}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\begin{document}
\title{Complete Realization and Minimal Size of\\ Higher Compatibility Obstructions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For a subgroup \(H\) of a direct product, let \(H^{[k]}\) consist of
the tuples passing all tests on at most \(k\) coordinates. With \(k\ge2\) fixed and
\(H\trianglelefteq H^{[k]}\), the possible nontrivial quotients
\(H^{[k]}/H\) on finitely many coordinates are exactly the nilpotent groups
of positive class. For class \(c\) the least number of coordinates is \(kc+1\).
We characterize all images of coordinate kernels under one quotient
map. For tests covering the coordinates, the covering number determines
which quotients \(P/H\) occur with \(H\) and \(P\) having equal tested
projections. If the tests cover all pairs, we can take \(P\) to be the
full test closure. One construction minimizes every kernel image at
once. For singleton tests we realize each finite nilpotent group of class
less than \(m\) with \(m\) isomorphic finite factors, answering
Ferudun's finite-factor existence question. We also compute
the least congruences forced by lower bounds on kernel images in Mal'cev
varieties and give a multilinear description for algebras over operads.
\end{abstract}



\section{What can escape local tests?}\label{sec:intro}

Every pair of bits extends to a word of even parity in \(\F_2^3\),
yet \(111\) fails parity. The group of words passing all pair tests
is twice the size of the parity subgroup. Can such a quotient be
nonabelian? Four coordinates never suffice. With five, every group
of nilpotency class two occurs.

Let \(I\) be a set of \(m\ge2\) coordinates and let \(\pi_S\) be
projection onto the coordinates in \(S\subseteq I\). For a relation
\(H\subseteq\prod_{i\in I}G_i\) and a family \(\E\) of tests, put
\begin{equation}\label{eq:closure}
 H^{[\E]}=\{x:\pi_E x\in\pi_E H\text{ for every }E\in\E\},
 \qquad H^{[k]}=\bigcap_{1\le |E|\le k}\pi_E^{-1}(\pi_E H).
\end{equation}
Witnesses may vary with the test. For a subgroup \(H\), the closure
is a subgroup. When \(H\trianglelefteq H^{[\E]}\), the quotient
\(H^{[\E]}/H\) measures the obstruction to a common witness. We write \(P\sd\prod_i G_i\)
when the subgroup \(P\) projects onto each factor. Factor sizes may vary.

\begin{mainA}[Uniform tests]
Fix \(k\ge2\) and \(m>k\). A nontrivial group \(Q\) occurs as
\(H^{[k]}/H\) for a subdirect \(H\trianglelefteq H^{[k]}\) on \(m\)
coordinates if and only if \(Q\) is nilpotent of class \(c\) with
\(kc<m\). The factors can be finite whenever \(Q\) is finite.
Under one identification \(H^{[k]}/H=Q\) one can arrange
\[
 H^{[r]}/H=\gamma_{\ceil{r/k}}(Q)\qquad(k\le r\le m),
 \qquad H^{[2]}=H^{[k]},
\]
where \(\gamma_1(Q)=Q\) and \(\gamma_{a+1}(Q)=[\gamma_a(Q),Q]\).
\end{mainA}

The inverse problem retains more information if we distinguish the
individual tests. Given a subdirect product \(P\sd\prod_iG_i\)
and a surjection \(q:P\twoheadrightarrow Q\), put
\begin{equation}\label{eq:diag}
 K_S=\ker(\pi_S|_P),\qquad D_S=q(K_S).
\end{equation}
Thus \(D_S\) consists of the changes in the quotient that are possible
while the coordinates in \(S\) stay fixed. We call the family
\((D_S)_{S\subseteq I}\) the \emph{obstruction diagram}.
A product relation \(P\) is \emph{pairwise determined} if \(P=P^{[2]}\).

\begin{mainB}[All supports at once]
Normal subgroups \(D_S\trianglelefteq Q\) occur in \eqref{eq:diag}
if and only if
\[
 D_\varnothing=Q,\quad D_I=1,\quad D_T\le D_S\ (S\subseteq T),
 \qquad [D_S,D_T]\le D_{S\cup T}.
\]
The realizing \(P\) can be pairwise determined. Now prescribe only
\(D_E=Q\) on a family \(\E\) covering \(I\). Equivalently, \(H=\ker q\)
and \(P\) must have equal tested projections.
Write \(\nu(S)\) for the least number of tests covering \(S\).
Existence is equivalent to \(\gamma_{\nu(I)}(Q)=1\).
Whenever a realization exists, the pointwise least diagram is
\(D_S=\gamma_{\max(1,\nu(S))}(Q)\).
\end{mainB}

In a Mal'cev variety the kernel of a homomorphism is a congruence.
Write \(0_A\) for equality on \(A\). For \(q:P\twoheadrightarrow A\)
the image \(D_J\) consists of the pairs \((qx,qy)\) with
\(\pi_Jx=\pi_Jy\). This is again a congruence (Section~\ref{sec:mc}).

\begin{mainC}[Prescribed lower bounds]
Let \(A\) belong to a Mal'cev variety. For a finite label set
\(\Lambda\), prescribe \(D_{E_a}\ge\beta_a\) with
\(\varnothing\ne E_a\subseteq I\) and \(\beta_a\in\Con A\).
Supports may repeat and need not cover \(I\). For \(J\ne\varnothing\) put
\[
 \delta_J=\bigvee_{\substack{C\subseteq\Lambda\\ J\subseteq\bigcup_{a\in C}E_a}}
                [\beta_a:a\in C],
\]
using the higher commutator, \([\beta]=\beta\) and empty join \(0_A\).
A realization onto \(A\) exists exactly when \(\delta_I=0_A\).
In general \(A/\delta_I\) is the largest quotient admitting the
induced requirements. One pairwise determined realization attains
the least images \(\delta_J/\delta_I\) simultaneously.
\end{mainC}

\paragraph{Relation to previous work.}
Testing a relation by its small projections is the representability
problem for constraint networks, studied for instance by
Gottlob~\cite{Gottlob}. For groups, Gorchakov's lemma
\cite[Lemma~1]{Gor65} bounds the class of \(P/H\) by \(m-1\) if
\(H\trianglelefteq P\) and both project onto the same \(m\) factors.
Gorchakov~\cite{Gor} gives sharp examples. See
\cite[Theorem~2.1 and the 2020 arXiv addendum]{KMR}.
Grouping coordinates along a shortest cover immediately gives the
necessary class bound in Theorem~B. The issue here is to reverse
the bound with the original, possibly overlapping, tests fixed.

Ordered face decompositions are standard in Host--Kra cube groups
\cite[Lemma~6.4]{GT}, \cite[Appendix~A]{GGY,GMV}. The multidegree
version in \cite[Definition~B.2]{GTZ} includes the cube used below.
Section~\ref{sec:group} uses its lower faces as the coordinates of a
subdirect product. Theorems~\ref{thm:groups} and~\ref{thm:cover} give Theorem~B.
Corollary~\ref{cor:uniform} gives Theorem~A.

Ferudun~\cite[Theorems~4.2 and~5.1]{Fer} constructs free factors for
nilpotent quotients of class less than \(m\) and gives finite factors
under an extra dimension-subgroup hypothesis. Applying the cube
description to his singleton generators answers the finite-factor
existence question in \cite[Remark~7.3]{Fer}
(Corollary~\ref{cor:finite}).

In a Mal'cev variety, the necessity of full-cover vanishing also
follows from Mayr and Ru\v{s}kuc~\cite[Theorem~4.1(a)]{MR}.
For a cover \(C\), embed \(P\) by the tested projections in \(C\)
together with \(q\). The last coordinate is determined by the others.
Saturation in that coordinate therefore forces the commutator of the
corresponding kernel images to be zero. See also
\cite[Remark~2.2]{KMR} for the supernilpotence bound.
Theorem~\ref{thm:observed} gives Theorem~C,
which Section~\ref{sec:design} applies to subalgebras. Section~\ref{sec:linear} relates the
two descriptions for multilinear algebras.

\section{Prescribing every coordinate kernel}\label{sec:group}

\subsection{Relative and absolute tests}

Throughout, a test design \(\E\) consists of nonempty proper subsets
of \(I\) covering \(I\). It \emph{covers pairs} if every pair lies in
some test. A relative realization has \(H\le P\sd\prod_iG_i\) with
\(\pi_E H=\pi_E P\) for \(E\in\E\). An absolute realization requires
\(P=H^{[\E]}\). In either case \(H\) projects onto every factor. If
\(P=P^{[2]}\) and \(\E\) covers pairs, the relative condition gives
\begin{equation}\label{eq:absolute}
 P\subseteq H^{[\E]}\subseteq H^{[2]}=P^{[2]}=P .
\end{equation}
Here \(H^{[\E]}\) is computed in the entire direct product.
Neither the factors nor \(P\) are fixed in advance. These conventions
apply to subalgebras as well. We identify \(\pi_\varnothing\) with
the map to a one-element object.

For \(q:P\twoheadrightarrow Q\) as in \eqref{eq:diag}, fix a subgroup
\(L\le Q\) and take \(H=q^{-1}(L)\). For any family \(\T\) of
additional tests, including the empty family, we have
\begin{equation}\label{eq:relative}
 P\cap H^{[\T]}=\bigcap_{J\in\T} HK_J
      =q^{-1}\left(\bigcap_{J\in\T}LD_J\right).
\end{equation}
A witness in \(H\) differs from the candidate by an element
of \(K_J\), and \(HK_J\) contains \(\ker q\). Thus the original tests
have equal projections exactly when \(LD_E=Q\) for each \(E\in\E\).
If \(L\) is core-free, then
\(\core_P H=q^{-1}(\core_Q L)=\ker q\), so we also recover the
faithful coset action. The core is the intersection of all conjugates.
A coset space carries the quotient group structure only for normal \(L\).

\subsection{Ordered products on a cube}

We use the subsets of \(I\) as vertices. For \(g\in Q\) define
\[
 u_S(g)(U)=
 \begin{cases}
 g& S\subseteq U,\\
 1& S\nsubseteq U .
 \end{cases}
\]
This function changes only on the upper face based at \(S\).
Fix a linear order refining inclusion. All ordered products below
refer to this order. We use \([x,y]=x^{-1}y^{-1}xy\).

\begin{lemma}[Face collection]\label{lem:faces}
Suppose \(N_S\le Q\) and \([N_S,N_T]\le N_{S\cup T}\) for every
\(S,T\subseteq I\). No endpoint conditions are needed. The group
generated by the \(u_S(N_S)\) consists exactly of the functions
\begin{equation}\label{eq:col}
 f(U)=\prod_{S\subseteq U}^{\longrightarrow}g_S,\qquad g_S\in N_S.
\end{equation}
The coefficients are unique. Restriction to \(2^V\) keeps precisely
the coefficients indexed by \(S\subseteq V\).
\end{lemma}
\begin{proof}
Pointwise computation gives
\[
 [u_S(g),u_T(h)]=u_{S\cup T}([g,h]).
\]
If \(S\) precedes \(T\), then \(S\cup T\) is \(T\) or comes later.
Consequently each face subgroup normalizes the subgroup generated
by the later faces. Induction from the last face gives the ordered
product. At the vertex \(U\) the last relevant factor is \(g_U\).
Multiplying \(f(U)\) on the left by the inverse of the ordered product
of the proper-subset coefficients recovers \(g_U\). The same recursion
on \(2^V\) proves the last assertion.
\end{proof}

For the diagrams below this is the multidegree cube construction of
Green, Tao and Ziegler \cite[Definitions~6.7, 6.8 and B.2]{GTZ}.
In fact, set \(Q_{\mathbf a}=D_{\{i:a_i>0\}}\) for
\(\mathbf a\in\mathbb N_0^I\). Under \eqref{eq:groupcond} this
is a filtration, since addition of multi-indices takes the union
of their supports. The standard unit directions give the subgroups
\(u_S(D_S)\). A related group construction appears in
\cite[Section~3]{KMR}.

\begin{theorem}[Exact group diagrams]\label{thm:groups}
A family of normal subgroups of \(Q\) is of the form
\eqref{eq:diag} precisely when
\begin{equation}\label{eq:groupcond}
 D_\varnothing=Q,\quad D_I=1,\quad D_T\le D_S\ (S\subseteq T),
 \qquad [D_S,D_T]\le D_{S\cup T}.
\end{equation}
One may require \(P=P^{[2]}\). For finite \(Q\) the construction gives
\[
 |P|=\prod_{S\subseteq I}|D_S|,\qquad
 |G_i|=\prod_{S:\,i\notin S}|D_S|.
\]
For a prescribed subgroup \(L\le Q\) the extra conditions \(LD_E=Q\)
are necessary and sufficient for a relative realization with
\(H=q^{-1}(L)\).
\end{theorem}

\begin{proof}
Every \(K_S\) is normal and \([K_S,K_T]\le K_S\cap K_T=K_{S\cup T}\).
Taking images gives the commutator law. The endpoints and reverse
inclusions follow from the projections.

Conversely use Lemma~\ref{lem:faces} with \(N_S=D_S\). Observe a
function at coordinate \(i\) by restricting to the lower face
\(2^{I\setminus\{i\}}\). Let \(G_i\) be the image of this restriction
and \(P\) the joint image. Each proper coefficient is visible in some
coordinate, and \(g_I=1\). Thus the observation map is injective.
Evaluation \(q(f)=f(I)\) is a well-defined homomorphism on \(P\)
and constant functions give a homomorphic section.

Take a tuple in \(P^{[2]}\). Two of its faces give the same coefficient
for every subset visible in both, since they have a common witness.
Use any visible copy for each proper coefficient and put \(g_I=1\).
Formula~\eqref{eq:col} reconstructs a function with exactly those
faces. This proves pairwise determination and gives the order formulas.

A function belongs to \(K_J\) exactly when all coefficients
with \(J\nsubseteq S\) are trivial. Indeed, these are the coefficients
read in at least one of the faces indexed by \(J\). Its top value therefore
lies in \(D_J\). Every \(g\in D_J\) occurs by using the single function
\(u_J(g)\). This proves equality for every \(J\), including the
endpoints. The last assertion follows from \eqref{eq:relative}.
\end{proof}

The coefficient at the empty set ensures surjectivity for arbitrary
diagrams. If the singleton groups already equal \(Q\), we can impose
\(g_\varnothing=1\). Lemma~\ref{lem:faces} still applies, the singleton
faces give every top value, and the argument for each nonempty \(J\)
is unchanged. We use this smaller construction below.

\subsection{Which chains can occur?}

\begin{theorem}[Complete filtration]\label{thm:chain}
Let \(2\le k<m\), and let
\(Q=F_k\ge F_{k+1}\ge\cdots\ge F_m=1\) be normal subgroups of \(Q\).
There is a subdirect \(H\trianglelefteq H^{[k]}\) with this chain as
\((H^{[r]}/H)_{r=k}^m\) under one isomorphism if and only if
\begin{equation}\label{eq:chain}
 [F_r,F_s]\le F_{\min(m,r+s)}\qquad(k\le r,s\le m).
\end{equation}
One may also impose \(H^{[2]}=H^{[k]}\).
\end{theorem}
\begin{proof}
Take \(P=H^{[k]}\), \(q\) the quotient map and \(L=1\). By
\eqref{eq:relative}, \(F_r=\bigcap_{|J|=r}D_J\).
Every set of size \(\min(m,r+s)\) is the union of sets \(S,T\)
of sizes \(r,s\), allowing overlap when \(r+s>m\). Apply
\eqref{eq:groupcond} to \(S,T\) and intersect over these unions.
Conversely put \(D_S=F_{\max(k,|S|)}\). The sum of the two indices
is at least \(\max(k,|S\cup T|)\), so \eqref{eq:chain} implies
\eqref{eq:groupcond}. Apply Theorem~\ref{thm:groups} and take
\(H=\ker q\). All tests of size at most \(k\) have \(D_E=Q\).
Equations~\eqref{eq:absolute} and \eqref{eq:relative} give the claim.
\end{proof}

\section{The covering number and the minimum size}\label{sec:cover}

Write \(\nu(S)=\min\{|C|:C\subseteq\E,\ S\subseteq\bigcup C\}\),
\(\tau=\nu(I)\), and \(v(S)=\max(1,\nu(S))\). Thus \(\nu(\varnothing)=0\).
Both \(\nu\) and \(v\) are monotone and subadditive under unions.
We use \([\gamma_a(Q),\gamma_b(Q)]\le\gamma_{a+b}(Q)\), the standard
lower central series estimate. It follows by induction on \(b\) from
the three subgroups lemma applied to \(\gamma_a,\gamma_{b-1},Q\)
modulo \(\gamma_{a+b}\).

\begin{theorem}[Least diagram for a design]\label{thm:cover}
There exists a relative realization with \(H\trianglelefteq P\) and
\(P/H\cong Q\) exactly when \(\gamma_\tau(Q)=1\). In every such
realization,
\begin{equation}\label{eq:least}
 D_S\ge\gamma_{v(S)}(Q),\qquad
 q(P\cap H^{[\T]})\ge\gamma_{\lambda(\T)}(Q),\qquad
 \lambda(\T)=\max\bigl(\{1\}\cup\{\nu(J):J\in\T\}\bigr).
\end{equation}
A single pairwise determined realization attains equality throughout,
for all \(S\) and all additional families \(\T\). If \(\E\) covers
pairs, the existence criterion also holds for absolute realizations.
\end{theorem}
\begin{proof}
For nonempty \(S\), choose tests \(E_1,\ldots,E_t\) covering it with
\(t=\nu(S)\). All \(D_{E_i}\) equal \(Q\). A left-normed commutator
of these subgroups is \(\gamma_t(Q)\) and lies in
\(D_{E_1\cup\cdots\cup E_t}\le D_S\). For \(t=1\) use the subgroup
itself. The endpoint \(S=I\) proves necessity. Conversely, if
\(\gamma_\tau(Q)=1\), then \(D_S=\gamma_{v(S)}(Q)\) satisfies
\eqref{eq:groupcond}, by subadditivity and the lower central series
estimate. Theorem~\ref{thm:groups} realizes these groups. For the
second assertion of \eqref{eq:least}, use \eqref{eq:relative} and
intersect the lower bounds. They lie in one descending chain, so
the largest index suffices. Finally use \eqref{eq:absolute}.
\end{proof}

For a relative pair \(H\le P\) without normality the class bound still
holds for the quotient by the normal closure of \(H\), since enlarging
\(H\) inside \(P\) preserves equality of the tested projections.
The quotient by the core behaves differently.

\paragraph{A stabilizer example.}
Let \(k\ge2\), \(m=k+1\), and embed
\(P=\F_3^m\rtimes\{1,-1\}\) in \((\F_3\rtimes\{1,-1\})^m\)
with the same sign in every coordinate. The surjection
\[
 q(x_1,\ldots,x_m,\epsilon)=
 \left(\textstyle\sum_i x_i,\epsilon\right)
 \quad\text{has target }\F_3\rtimes\{1,-1\}\cong S_3.
\]
Take \(L\) to be the stabilizer of \(0\) and \(H=q^{-1}(L)\).
A tuple passing all \(k\)-tests has matching signs. Conversely, any
\(k\) translations with matching signs extend to \(H\) by choosing
the last translation to make the sum zero. Hence \(H^{[k]}=P\).
Since \(L\) is core-free, \(P/\core_P H\cong S_3\), a nonnilpotent group.

\begin{corollary}[Uniform minimum]\label{cor:uniform}
For \(2\le k<m\), every nontrivial realizable \(Q\) has class
\(c\le\lfloor(m-1)/k\rfloor\). Conversely, for any nontrivial
nilpotent \(Q\) of class \(c\), the minimum is
\begin{equation}\label{eq:min}
                         m_{\min}=kc+1 .
\end{equation}
For every feasible \(m\), one example gives simultaneously
\(H^{[r]}/H=\gamma_{\ceil{r/k}}(Q)\) for \(2\le r\le m\).
\end{corollary}
\begin{proof}
Here \(\nu(S)=\ceil{|S|/k}\). Thus
\(\gamma_\tau(Q)=1\) is equivalent to \(\ceil{m/k}>c\), or
\(m>kc\). For the least diagram, \(P=H^{[2]}\), so all the indicated
closures lie inside \(P\). Now apply \eqref{eq:least}.
\end{proof}

\begin{example}[A nonabelian obstruction]\label{ex:d8}
For the dihedral group \(Q\) of order eight, \(\gamma_2(Q)\) is the
central subgroup of order two and \(\gamma_3(Q)=1\). At \(k=2\)
one needs five coordinates. In a minimum realization the successive
quotients for \(r=2,3,4,5\) can be
\(Q,\gamma_2(Q),\gamma_2(Q),1\). Thus increasing test size by one
need not change the obstruction.
\end{example}

\begin{example}[One replacement changes feasibility]\label{ex:triple}
On six coordinates take the ten triples containing \(1\). They
cover every pair. Each test covers only two of the five remaining
coordinates, and \(123,145,126\) cover all six, so \(\tau=3\).
Replace \(156\) by \(256\), using strings for sets. All pairs remain
covered, but \(134\) and \(256\) now cover all six. The first design
admits the dihedral quotient of Example~\ref{ex:d8}, whereas the
second admits only abelian normal quotients.
\end{example}

\paragraph{A connected design for which the distinction matters.}
On five coordinates take \(\E=\{12,23,34,45\}\). Here \(\tau=3\),
so the dihedral group of order eight occurs as a relative quotient.
In every absolute realization with \(H\trianglelefteq P\) the
quotient must be abelian. To see this, take \(P=H^{[\E]}\) and note that
\[
 K_{\{3\}}=K_{\{1,2,3\}}K_{\{3,4,5\}} .
\]
Every \((a,b,1,d,e)\in P\) splits as the product of
\((1,1,1,d,e)\) and \((a,b,1,1,1)\), both of which still pass the
four tests. The two displayed kernel subgroups have central images by
\eqref{eq:groupcond} with the complementary tests \(45\) and \(12\).
But \(D_{\{3\}}=Q\), since \(D_{\{3\}}\ge D_{\{2,3\}}=Q\). Thus even a
connected family of pair tests need not give the absolute conclusion.

\subsection{Finite factors and the kernel of the observation map}

There is a direct way to see where the lower central series enters
the existence criterion. Use the original tests as generators, without
first adjoining their subsets. Inside \(Q^{2^I}\) form
\[
 B=\langle u_E(Q):E\in\E\rangle,\qquad
 Z=\{f\in B:f(U)=1\text{ for all }U\subsetneq I\}.
\]
The joint observation on the \(m\) lower faces has kernel \(Z\).
We allow arbitrary \(Q\), including groups with \(\gamma_\tau(Q)\ne1\).

\begin{proposition}[Exact unobserved subgroup]\label{prop:based}
One has \(Z=u_I(\gamma_\tau(Q))\). More generally, for
\(\varnothing\ne J\subseteq I\) the top values of the functions in
\(B\) trivial on the lower faces indexed by \(J\) form exactly
\(\gamma_{\nu(J)}(Q)\).
\end{proposition}
\begin{proof}
Put \(N_\varnothing=1\) and \(N_S=\gamma_{\nu(S)}(Q)\) for
\(S\ne\varnothing\). Subadditivity gives the hypothesis of
Lemma~\ref{lem:faces}, even when \(N_I\ne1\).
The ordered product contains \(B\) since each generator belongs to
the corresponding factor. Vanishing on the
specified faces leaves only coefficients with \(S\supseteq J\).
Their product belongs to \(\gamma_{\nu(J)}(Q)\).
For the reverse inclusion choose a shortest cover of \(J\) by
\(E_1,\ldots,E_t\) and let \(U=\bigcup_j E_j\). The iterated
commutator of the corresponding face subgroups is
\(u_U(\gamma_t(Q))\), by the pointwise commutator identity.
For \(t=1\) take the face subgroup itself. These are subgroup
commutators, so products are allowed. The resulting subgroup is
trivial on the required faces and its top values fill \(\gamma_t(Q)\). For \(J=I\) only the top vertex
remains.
\end{proof}

If \(\E\) contains every nonempty subset of each of its tests, then
\(B\) is the entire ordered product in this proof. Indeed, a shortest
cover of \(S\ne\varnothing\) can be intersected with \(S\), giving
tests with union \(S\) and the same length. Thus every required face
subgroup occurs. For a general design one can add these smaller tests
without changing \(\nu\) or the closure.

\begin{corollary}[Finite factors for singleton tests]\label{cor:finite}
Let \(m\ge2\) and \(\gamma_m(Q)=1\). There are isomorphic groups
\(G_1,\ldots,G_m\) and two subdirect products \(H\trianglelefteq P\)
in \(\prod_iG_i\) with \(P/H\cong Q\) and \(P=P^{[2]}\). Each factor
embeds in \(Q^{\,2^{m-1}-1}\) and contains a copy of \(Q\).
For finite \(Q\) the factors have order
\begin{equation}\label{eq:order}
 |G_i|=\prod_{j=1}^{m-1}|\gamma_j(Q)|^{\binom{m-1}{j}} .
\end{equation}
In particular, every finite \(p\)-group of class at most \(m-1\)
occurs with \(m\) isomorphic finite \(p\)-group factors.
\end{corollary}
\begin{proof}
For the singleton design the generators \(u_{\{i\}}(Q)\) give the
group in \cite[Section~5]{Fer}, since each \(u_{\{i\}}\) is a
homomorphism and it suffices to use any generating set of \(Q\).
The joint kernel
is \(u_I(\gamma_m(Q))=1\) by Proposition~\ref{prop:based}.
Take \(P\) to be the joint image and \(H\) the kernel of top
evaluation. A singleton face generator changes the top arbitrarily
while fixing the corresponding observation. Thus \(H\) projects
onto each \(G_i\). The coefficient description above gives pairwise
determination as in Theorem~\ref{thm:groups}. It also gives
\eqref{eq:order} by counting nonempty subsets of \(I\setminus\{i\}\).
The empty vertex is fixed. A different singleton generator embeds
\(Q\) in \(G_i\), and coordinate permutations identify all factors.
\end{proof}

For singleton tests \(B\) is the subgroup of the lower central
Host--Kra cube group with value \(1\) at the empty vertex.
Indeed the face coordinates of support size \(j>0\) range over
\(\gamma_j(Q)\), and fixing the empty vertex removes the constant
factor. Thus the injectivity used here is also the usual uniqueness
of the missing corner \cite[Proposition~A.5 and Corollary~A.14]{GMV}
for the filtration of degree at most \(m-1\).

This applies to the finite-factor existence question in
\cite[Remark~7.3]{Fer}. The additional hypothesis in
\cite[Theorem~5.1]{Fer} on the integral dimension subgroup is
unnecessary. The order in \eqref{eq:order} need not be optimal.
For the dihedral group of order eight and \(m=3\), it gives \(128\),
whereas \cite[Proposition~6.3]{Fer} gives factors of order \(32\).

\begin{remark}[Why the ambient group matters]\label{rem:abs}
For singleton tests, absolute closure of a subdirect group is the full
product. If \(H\) is normal in that product, each factor image in
the quotient commutes with the image of the product of the other
factors. The latter image is the whole quotient by subdirectness of
\(H\). The quotient is therefore abelian. Conversely every abelian
group occurs by taking the kernel of addition on \(m\) copies.
Corollary~\ref{cor:finite} gives relative realizations, which need
not have \(P=H^{[1]}\).
\end{remark}

\subsection{Closed algebraic groups}

\begin{corollary}\label{cor:alggrp}
For affine algebraic groups over an algebraically closed field of
characteristic zero, Theorems~\ref{thm:groups} and~\ref{thm:cover}
hold with closed subgroups, geometric images and closed commutator
subgroups. Connected diagram entries give connected \(P\) and \(G_i\).
For a nontrivial connected nilpotent target of class \(c\), the
minimum in \eqref{eq:min} is attained with connected factors.
\end{corollary}
\begin{proof}
Work on geometric points. Images of homomorphisms of algebraic
groups are closed. A constructible subgroup contains an open
dense subset of its closure, and every translate of this subset in
the closure meets it. Here constructibility follows from Chevalley's theorem \cite{Stacks}. The coefficient map of Lemma~\ref{lem:faces} on the whole
power of \(Q\) is an isomorphism of varieties by its triangular
inverse. Hence the product of the prescribed closed subgroups gives
a closed group of functions. The same recursion recovers its
coefficients regularly from its observed faces since \(D_I=1\).
All maps in the realization are therefore morphisms. For subgroups \(U,V\), taking closures of the inputs does not
change the closed group generated by their commutators. This follows
by continuity in each variable. Induction therefore identifies the
closed lower central terms with the closures of the abstract ones.
For connected \(Q\), each closed lower central term is connected by
induction, since products of commutator images and their inverses
are connected sets containing the identity. The remaining
connectedness assertions follow from products and images.
\end{proof}

\section{Observed cubes in a Mal'cev variety}\label{sec:mc}

The group proof used a coefficient for each support. In a general
Mal'cev variety we use one cube axis for each \emph{requirement}.
Several axes may have the same support. An observation fixes some
axes at zero and reads the entire remaining face.

\subsection{Congruence images and forks}

Fix a variety with a term \(p\) satisfying
\(p(x,y,y)=p(y,y,x)=x\). Write \(\Con A\) for the congruence lattice
of \(A\), with equality \(0_A\) and universal relation \(1_A\).
For a surjection \(q:P\twoheadrightarrow A\), \(\theta=\ker q\),
write \(q_*\alpha=(\alpha\vee\theta)/\theta\) under the induced
identification. Congruences in this variety permute, so
\(\alpha\vee\theta=\alpha\circ\theta=\theta\circ\alpha\).
Consequently \(q_*\alpha\) consists of the actual pairs
\((qx,qy)\) with \(x\mathrel\alpha y\). Moreover, in representing
such a pair we may prescribe the lift \(x\) of its first entry.

We use Bulatov's higher commutator \cite{Bulatov}, with
\([\alpha]=\alpha\). The identities used below are symmetry,
monotonicity, the meet bound, distributivity over nonempty joins
in each argument, and the fact that deletion of an argument from
a list of length at least two can only increase the commutator
\cite{AM,Opr}. We will need the full image identity
\begin{equation}\label{eq:direct}
 [q_*\alpha_1,\ldots,q_*\alpha_t]
     =q_*[\alpha_1,\ldots,\alpha_t].
\end{equation}
Indeed, apply the quotient identity \cite[Section~5, (HC6)]{Opr}
to \(\alpha_j\vee\theta\), which all contain \(\theta\). Expanding
the joins by (HC7), every additional term lies below \(\theta\)
by the meet bound. These terms disappear in the quotient. Equivalently, apply
\cite[Lemma~2.3]{MR} to the graph of \(q\).

For a finite axis set \(\Lambda\) and \(\beta_a\in\Con A\), let
\(\Delta_\Lambda\le A^{2^\Lambda}\) be generated by constant cubes
and the elementary cubes
\[
 W\longmapsto
   \begin{cases}
    x & a\notin W,\\
    y & a\in W ,
   \end{cases}
 \qquad x\mathrel{\beta_a}y .
\]
For \(C\subseteq\Lambda\), write \(\Delta_C\) for the cube on the
axes in \(C\) alone, with \(\Delta_\varnothing=A\).
Restriction to \(2^C\) and extension by \(W\mapsto W\cap C\)
preserve these cube relations, as is seen on the generators.

\begin{lemma}[Opr\v{s}al's fork formula {\cite[Theorem~1.2]{Opr}}]\label{lem:fork}
For nonempty \(C\), the commutator \([\beta_a:a\in C]\) consists
of all top pairs \((f(C),g(C))\) of cubes \(f,g\in\Delta_C\)
agreeing at every proper subset of \(C\).
\end{lemma}

For one axis this follows directly from \(\Delta_{\{a\}}=\beta_a\).
For any subdirect \(P\sd\prod_i G_i\) and surjection to \(A\), the
diagram \(D_S=q_*\ker(\pi_S|_P)\) satisfies
\begin{align}
 &D_\varnothing=1_A,\quad D_I=0_A,\quad
 D_T\le D_S\quad(S\subseteq T),\label{eq:ep}\\
 &[D_{S_1},\ldots,D_{S_t}]\le D_{S_1\cup\cdots\cup S_t}
       \quad(t\ge2).\label{eq:hclaw}
\end{align}
Before taking images the intersection of the kernels is
the kernel for the union. Apply the meet bound and \eqref{eq:direct}.
One does not need direct images to preserve intersections.

\paragraph{Comparison with the group calculation.}
In the variety of groups, a cube with universal axis labels is
generated by constant cubes and singleton face functions. An elementary
cube with values \(x,y\) is the product of the constant \(x\) and
\(u_{\{i\}}(x^{-1}y)\). Constants normalize the singleton-generated
group \(B\) of Section~\ref{sec:cover}. Thus the cubes taking value
\(1\) at the empty vertex are exactly \(B\). A fork pair gives, by
pointwise division, a cube trivial off the top, and conversely every
such cube gives a fork against the identity cube
(cf.~\cite[Proposition~3.6]{Opr}). Proposition~\ref{prop:based}
then identifies the identity class of the \(m\)-fold universal
commutator with \(\gamma_m(Q)\).

\subsection{Computing the least forced congruences}

Take a finite set \(\Lambda\) of labels. A label \(a\) specifies a
nonempty \(E_a\subseteq I\) and a congruence \(\beta_a\) of \(A\).
Write \(E(C)=\bigcup_{a\in C}E_a\) and set
\begin{equation}\label{eq:delta}
 \delta_\varnothing=1_A,\qquad
 \delta_J=\bigvee_{\substack{\varnothing\ne C\subseteq\Lambda\\
                         J\subseteq E(C)}}[\beta_a:a\in C]
            \quad(\varnothing\ne J\subseteq I),
\end{equation}
where an empty join is \(0_A\). The family decreases as \(J\) grows.
For example, if the two supports are \(\{1,2\}\) and \(\{2,3\}\)
on three coordinates, then \(\delta_{\{2\}}=\beta_1\vee\beta_2\),
whereas \(\delta_{\{1,3\}}=\delta_I=[\beta_1,\beta_2]\).
The two requirements constrain the middle coordinate separately
and the extreme pair only through their commutator.

Suppose we seek a model over \(A/\gamma\) such
that at \(E_a\) the kernel image contains the image of \(\beta_a\).
For the quotient map \(\lambda:A\to A/\gamma\), every such model
must satisfy
\begin{equation}\label{eq:forced}
 D_J\ge\lambda_*\delta_J\quad(J\subseteq I),\qquad
 \gamma\ge\delta_I.
\end{equation}
This follows by applying \eqref{eq:hclaw} to each cover in
\eqref{eq:delta}, using \eqref{eq:direct} and monotonicity.
The next theorem attains all these bounds together.

\begin{theorem}[Observed-cube realization]\label{thm:observed}
Put \(B_i=\{a\in\Lambda:i\notin E_a\}\) and let
\(\rho:\Delta_\Lambda\to\prod_i\Delta_{B_i}\) record the
restrictions to \(2^{B_i}\). Its image \(P\) is subdirect and
pairwise determined. For every \(\gamma\ge\delta_I\) there is a
surjection \(q:P\twoheadrightarrow A/\gamma\) satisfying
\begin{equation}\label{eq:achieved}
 q(\rho f)= f(\Lambda)/\gamma,\qquad
 q_*\ker(\pi_J|_P)=(\delta_J\vee\gamma)/\gamma
        \quad(J\subseteq I).
\end{equation}
When \(\delta_I=0_A\), \(\rho\) is injective. If \(A\) is finite,
all the algebras constructed here are finite.
\end{theorem}
\begin{proof}
Write \(e(f)=f(\Lambda)\) and \(\eta_J=\ker(\pi_J\rho)\).
Both \(e\) and each coordinate of \(\rho\) are onto, by constant
cubes and extension, respectively. We first show
\begin{equation}\label{eq:lift}
                         e_*\eta_J=\delta_J .
\end{equation}
For \(J=\varnothing\) this is surjectivity. For \(J\ne\varnothing\)
the observed vertices are exactly the \(W\) with
\(J\nsubseteq E(W)\). In particular the empty vertex is observed.

\emph{The lower bound.}
If \(J\subseteq E(C)\), take a top fork on \(\Delta_C\) and extend
its two cubes by ignoring the other axes. For every \(i\in J\)
some axis in \(C\) is absent from \(B_i\). On \(2^{B_i}\) the
extended cubes therefore read only proper vertices of \(2^C\), where
they agree. Their top pair belongs to \(e_*\eta_J\). Apply
Lemma~\ref{lem:fork} and take the join over \(C\).

\emph{The upper bound.}
Take \(f\mathrel{\eta_J}g\) and reduce their values modulo
\(\delta_J\). We show agreement at every \(W\), in order of
increasing size. The observed vertices are already equal. At an
unobserved \(W\), restrict both cubes to \(2^W\). After reduction
these are cubes for the images of the congruences on those axes,
as follows by mapping the generators. All proper vertices now agree
by induction. Since \(J\subseteq E(W)\), the commutator of these axes
appears in \eqref{eq:delta}, and its image vanishes by
\eqref{eq:direct}. Lemma~\ref{lem:fork} gives agreement at \(W\).
This proves \eqref{eq:lift}. Taking \(J=I\), we have shown that two cubes with the same
observations agree at \emph{every} vertex modulo \(\delta_I\).
In particular \(\rho\) is injective if \(\delta_I=0_A\).

It follows that \(\lambda e\) factors through \(\rho\), giving the
surjection \(q\). Lifting a pair in \(P\) shows that
\(\rho_*\eta_J=\ker(\pi_J|_P)\). Thus
\(q_*\rho_*\eta_J=\lambda_* e_*\eta_J\), proving \eqref{eq:achieved}.

\emph{Gluing.}
Each tuple in \(P^{[2]}\) has local cubes that agree on
each intersection \(2^{B_i\cap B_j}\). Start by extending one
local cube. Suppose \(f\) already satisfies several observations and
the next local cube is \(g\) on \(2^{B_i}\). Put
\[
 h(W)=f(W\cap B_i),\qquad g'(W)=g(W\cap B_i),\qquad
 f'=p(f,h,g')
\]
pointwise. These are cubes. On the new face, \(h=f\) and hence
\(f'=g\). On every previous face, \(h=g'\) by agreement on the
intersection, so \(f'=f\). This constructs a common extension.
The argument includes \(B_i=\varnothing\), when its face has just
one vertex. Finiteness is immediate from the finite powers used.
\end{proof}

\begin{corollary}[Complete congruence diagrams]\label{cor:full}
Conditions \eqref{eq:ep}--\eqref{eq:hclaw} characterize the
realizable congruence diagrams, even with \(P=P^{[2]}\).
For the union law it is enough to check families irredundant for
their union, hence of length at most \(m\).
\end{corollary}
\begin{proof}
Use one label of value \(D_S\) for each nonempty \(S\).
For \(J\ne\varnothing\), the label \(J\) gives \(\delta_J\ge D_J\).
Each covering list contributes at most \(D_J\) by the union law and
reverse inclusion. Thus \(\delta_J=D_J\), including at \(I\), and
Theorem~\ref{thm:observed} applies. For the finite check, delete
redundant entries until each remaining set has a private coordinate.
Deletion only increases the commutator. A singleton list uses the
unary convention, and an empty union imposes no condition.
\end{proof}

For a partially prescribed diagram, taking lower bounds as labels
need not preserve equality at their own supports. Exact prescribed
values on \(A\) are feasible precisely when \(\delta_I=0_A\) and
\(\delta_{E_a}=\beta_a\) for every label. This follows from
\eqref{eq:forced} and \eqref{eq:achieved}.

\section{Fixed tests and variable test size}\label{sec:design}

Let \(L\) be a nonempty subalgebra of \(A\). For
\(\beta\in\Con A\), let \(\beta[L]\) be the union of the classes
meeting \(L\). We seek \(q:P\twoheadrightarrow A\) and
\(H=q^{-1}(L)\) with the same tested projections as \(P\).
For any \(J\subseteq I\) and \(x\in P\),
\begin{equation}\label{eq:sat}
 \pi_Jx\in\pi_JH\quad\Longleftrightarrow\quad qx\in D_J[L].
\end{equation}
A witness gives the congruence pair. Conversely the lifting
property preceding \eqref{eq:direct} lets us represent a pair
\((qx,l)\), \(l\in L\), with the prescribed first lift \(x\).

The same saturation condition occurs in a related problem.
Kearnes and Rasstrigin~\cite[Theorem~3.1]{KR} represent a
subalgebra as a retract of a finite subdirect power under saturation
by a congruence supernilpotent in the two-term sense. Here we prescribe
the subsets of coordinates on which \(H\) and \(P\) must agree, and
allow a separate congruence for each test.

\begin{theorem}[Test criterion for a subalgebra]\label{thm:subalg}
A relative realization exists if and only if one can choose
\(\beta_E\in\Con A\), \(E\in\E\), with
\[
 \beta_E[L]=A\quad(E\in\E),\qquad
 [\beta_E:E\in C]=0_A
 \quad\text{for every inclusion-minimal cover \(C\) of \(I\)}.
\]
The realizing \(P\) may be pairwise determined, so for designs
covering pairs this is also the absolute criterion.
\end{theorem}
\begin{proof}
Use \(\beta_E=D_E\) for necessity, by \eqref{eq:sat} and
\eqref{eq:hclaw}. Conversely a commutator for any cover lies below
that for a minimal subcover. Thus \(\delta_I=0_A\), and
Theorem~\ref{thm:observed} realizes \(D_E\ge\beta_E\). Now apply
\eqref{eq:sat} and \eqref{eq:absolute}.
\end{proof}

\subsection{A singleton and the sharp cost}

Put \(\chi_t(A)=[1_A,\ldots,1_A]\) with \(t\) arguments, including
\(\chi_1(A)=1_A\). For nontrivial \(A\) its supernilpotence class
is \(c(A)=\min\{c\ge1:\chi_{c+1}(A)=0_A\}\), with value \(\infty\)
if the set is empty.

\begin{corollary}[The singleton case]\label{cor:sn}
Requiring \(D_E=1_A\) on all tests is feasible precisely when
\(\chi_\tau(A)=0_A\). The least diagram is \(D_J=\chi_{v(J)}(A)\).

Suppose now that \(A\) is nontrivial, that \(L=\{e\}\) is a
one-element subalgebra, and that \(H=q^{-1}(L)\).
Then the requirements above are equivalent to equality of the
tested projections. Under these assumptions, for uniform \(k\ge2\)
the minimum number of coordinates in an absolute realization is
\(kc(A)+1\) when \(c(A)<\infty\). If \(c(A)=\infty\) no realization
on finitely many coordinates exists.
\end{corollary}
\begin{proof}
Use all universal congruences as labels. Since the \(\chi_t(A)\)
decrease, a shortest cover of \(J\) gives the entire join in
\eqref{eq:delta} for \(J\ne\varnothing\). Apply
Theorem~\ref{thm:observed}. A single class fills \(A\) precisely
for the universal congruence. The uniform calculation is the one
in Corollary~\ref{cor:uniform}.
\end{proof}

The restriction to a singleton matters. In the stabilizer example
of Section~\ref{sec:cover}, \(A=S_3\) has \(c(A)=\infty\):
its lower central series stabilizes at the alternating subgroup of
order three. Yet for the two-element point stabilizer \(L\),
the example gives an absolute realization on \(k+1\) coordinates
for every \(k\ge2\). Replacing \(L\) by the identity subgroup in
that example would force the sign to be positive, changing even
the singleton projections.

\begin{example}[Binary data do not determine the cost]\label{ex:four}
For \(n\ge2\) take the additive group of \(\F_2^2\) with zero and
the additional operation
\[
 \mu_n((x_1,y_1),\ldots,(x_n,y_n))=(0,x_1\cdots x_n).
\]
This algebra \(A_n\) is polynomially equivalent to the
two-dimensional case of Aichinger and Mudrinski
\cite[Proposition~6.1 and Example~6.2]{AMex}. Reverse the basis
order there and specialize the operation arity to \(n\). Their
additional unary shift is obtained by fixing the last \(n-1\)
inputs of \(\mu_n\) to \((1,0)\). We give the calculation to
explain the effect on test size.

Write \(\omega\) for equality of the first coordinates.
The congruences are \(0<\omega<1\). Indeed, an additive congruence
subgroup containing a vector with first coordinate one contains
\((0,1)\) by applying \(\mu_n\) with the remaining inputs fixed,
so it is the whole group. The vertical subgroup is compatible.
On Boolean cube variables \(z_j\), every first component is affine
linear, and every second component is a sum of an affine function
and products of at most \(n\) affine first components. Thus a
difference supported at the top of a \(t\)-cube is zero for \(t>n\),
since a nonzero such component has unique multilinear representative
\(z_1\cdots z_t\). For \(t\ge2\) the first component of any top
difference vanishes. If one axis is labelled \(\omega\), all first
components are independent of its switch. That switch can contribute
only a linear summand to the second component, so no top difference
is possible in arity at least two. Finally, on \(n\) universal axes
the operation itself gives a vertical top fork against zero.
By Lemma~\ref{lem:fork} and deletion,
\[
 [1,\omega]=0,\qquad \chi_t(A_n)=
 \begin{cases}\omega&2\le t\le n,\\0&t>n.\end{cases}
\]
Together with the meet bound and symmetry these identities
determine the whole binary commutator table. The tables coincide, but the costs for \(L=\{0\}\) are
\(kn+1\). The operation arity varies with \(n\).

For a concrete failure of the binary union law as a criterion, take
\(n\ge3\), \(m=2k+1\), and give sets of sizes at most \(k\) value
\(1\), sizes \(k+1,\ldots,2k\) value \(\omega\), and \(I\) value
\(0\). The binary law holds, yet three \(k\)-sets cover \(I\) and
\(\chi_3(A_n)=\omega\). This diagram cannot occur.
\end{example}

\subsection{Which uniform test sizes are possible for a proper subalgebra?}

For finite \(A\) and \(\varnothing\ne L<A\) we can characterize the
admissible test sizes while allowing \(m\) to vary. Let
\(\B\) be the set of inclusion-minimal congruences \(\beta\) with
\(\beta[L]=A\), and write \(u=|\B|\). This is nonempty and excludes
\(0_A\). Call \(F\subseteq\B\) \emph{persistent} if every nonempty
list of elements of \(F\), with repetitions allowed, has nonzero
commutator. Put
\[
 \rho_A(L)=\min\{s:\B=F_1\cup\cdots\cup F_s,\quad
                          F_j\text{ persistent}\},
\]
with minimum \(\infty\) when no such cover exists.

Equivalently, \(F\) is persistent when its extended commutator
with empty fixed list \cite[Section~9, equation~(9.1)]{AMseq} is
nonzero. Indeed, for nonempty \(F\) the meet of the commutators of
all nonempty lists from \(F\) is realized by a single list. Take
one list for each of the finitely many values and concatenate them.
Deletion bounds this commutator by each value, so it equals their
meet. For \(F=\varnothing\) use the empty meet \(1_A\).

\begin{theorem}[Uniform test sizes]\label{thm:spectrum}
For \(k\ge2\), an absolute realization on some \(m>k\) exists
if and only if \(k<\rho_A(L)\). Every integer \(k\ge2\) is possible exactly
when some supernilpotent congruence \(\beta\) satisfies
\(\beta[L]=A\), where supernilpotence means that some repeated
commutator of \(\beta\) is zero.
\end{theorem}
\begin{proof}
It suffices to test sets of size exactly \(k\), since every smaller
set extends to one of them. Given a realization, use
Theorem~\ref{thm:subalg} to label every \(k\)-set by a member of
\(\B\). Shrinking the labels preserves vanishing by monotonicity. Every covering list
must have zero commutator. For a persistent \(F\) the tests labelled
in \(F\) therefore miss a coordinate. If at most \(k\) persistent
sets covered \(\B\), choose one missed coordinate for each, then a
\(k\)-set containing all the chosen coordinates. Its label belongs
to one of those persistent sets, which is impossible.

Conversely choose for each nonpersistent subset a finite list with
zero commutator. Let \(b\ge1\) bound all multiplicities in these
finitely many lists, taking \(b=1\) if there are none. For each
maximal persistent \(F\), make a disjoint block of
\(k(b-1)(u-|F|)+1\) coordinates. Enlarge a block if necessary so
that \(m>k\). Each \(k\)-set meets at most \(k\) blocks. Since
\(k<\rho_A(L)\), label it by a member of \(\B\) outside the union
of the corresponding \(F\)'s.

Suppose a cover has nonzero commutator. The labels occurring at
least \(b\) times form a persistent set, since otherwise the cover
contains a chosen zero list and deletion gives a contradiction.
Extend this set to a maximal persistent \(F\). Only labels outside
\(F\) can meet its block, and there are at most
\((b-1)(u-|F|)\) tests with such labels. These tests cannot cover
the block. Theorem~\ref{thm:subalg} now gives the realization.

Finally \(\rho_A(L)=\infty\) precisely when some singleton in
\(\B\) is not persistent, since otherwise the singletons cover
\(\B\). This is equivalent to a supernilpotent member of \(\B\).
Every congruence saturating \(L\) contains a minimal one, and
supernilpotence passes to smaller congruences.
\end{proof}

The bound \(b\) is existential. The argument does not assume that
an equality of successive commutators implies stabilization.

\section{Multilinear operations and their arities}\label{sec:linear}

Let \(\PP\) be a symmetric linear operad over a field, with identity
and \(\PP(0)=0\). Thus an algebra \(A\) has multilinear operations
\(\theta_p:A^{\otimes t}\to A\), \(p\in\PP(t)\), with substitution
and permutation as in \cite{LV}. Ideals are linear subspaces stable
under insertion into any one slot of any operation, including unary
ones. We give a direct construction that retains the linear coordinates
and their dimensions.

\begin{theorem}[Ideal diagrams]\label{thm:lin}
Ideals \(D_S\) of \(A\) occur as \(q(\ker(\pi_S|_P))\) for a
surjection of \(\PP\)-algebras \(q:P\twoheadrightarrow A\) from
a subdirect product precisely when
\begin{align}
 &D_\varnothing=A,\quad D_I=0,\quad D_T\subseteq D_S
      \quad(S\subseteq T),\notag\\
 &\theta_p(D_{S_1},\ldots,D_{S_t})\subseteq D_{\bigcup_j S_j}
      \quad(t\ge1,\ p\in\PP(t)).\label{eq:lin}
\end{align}
One can take \(P=P^{[2]}\), with
\(\dim P=\sum_S\dim D_S\) and
\(\dim G_i=\sum_{i\notin S}\dim D_S\).
\end{theorem}
\begin{proof}
For necessity, lift the inputs to the indicated kernels. At each
coordinate in the union, some input is zero. Multilinearity gives
zero output there. For sufficiency take all functions of the form
\begin{equation}\label{eq:mob}
 f(U)=\sum_{S\subseteq U}a_S,\qquad a_S\in D_S .
\end{equation}
The coefficient \(a_U\) is uniquely recovered by subtracting all
proper-subset coefficients. For inputs \(f_j\) with coefficients
\(a_{j,S}\), the coefficient at \(R\) of their pointwise operation is
\[
 \sum_{S_1\cup\cdots\cup S_t=R}
       \theta_p(a_{1,S_1},\ldots,a_{t,S_t})\in D_R .
\]
Thus the functions form a subalgebra of \(A^{2^I}\). Restriction
to \(2^{I\setminus\{i\}}\) retains exactly the coefficients with
\(i\notin S\). Use the images as factors. All proper coefficients
are visible and agree wherever seen twice in a pairwise compatible
tuple. Setting \(a_I=0\) therefore gives both injectivity and
pairwise determination. The dimensions follow by counting coefficients.

Top evaluation is onto by constant functions. The kernel for \(J\)
retains just the coefficients with \(J\subseteq S\). Their sum
belongs to \(D_J\), and \(a_J\) alone realizes any prescribed member.
\end{proof}

Checking \eqref{eq:lin} on generating operations suffices, by induction
under substitution and linear combinations. A homomorphism preserving
the diagram acts coefficientwise, so the construction is functorial
for fixed \(I\). For differential graded algebras over a differential
graded operad, use homogeneous operations and ideals that are graded
subcomplexes. The coefficient maps commute with the differential.
The resulting realization is strict.

\subsection{The relevant filtration}

Use all operation arities at least the specified threshold, including
composites. Put
\begin{equation}\label{eq:gamma}
 \Gamma_d(A)=\sum_{t\ge d,\ p\in\PP(t)}\im(\theta_p:A^{\otimes t}\to A).
\end{equation}
The filtration \(\Gamma_d(A)\) is the \(J_d(A)\) of Deval,
Hartl and Van der Linden~\cite[Proposition~6.7(2)]{DHL}. They relate
it to the Higgins lower central series in \cite[Theorem~6.12]{DHL}.
Vanishing in sufficiently high arity is the operadic nilpotence
condition \cite[author version, Definition~5.5]{CCN}. The identity gives
\(\Gamma_1=A\). By substitution,
\begin{equation}\label{eq:insert}
 \theta_p(\Gamma_{a_1},\ldots,\Gamma_{a_t})
 \subseteq\Gamma_{a_1+\cdots+a_t}\qquad(a_j\ge1).
\end{equation}
In particular the \(\Gamma_d\) are descending ideals.

\begin{theorem}[Least ideals and minimum size]\label{thm:opcost}
A relative realization with \(H=\ker q\) exists exactly when
\(\Gamma_\tau(A)=0\). The pointwise least diagram is
\(D_S=\Gamma_{v(S)}(A)\). The same realization gives
\[
 q(P\cap H^{[\T]})=\Gamma_{\lambda(\T)}(A)
\]
for every additional family \(\T\), with \(\lambda\) as in
\eqref{eq:least}. In the uniform case \(k\ge2\), if \(A\ne0\) and
\(c=\max\{d:\Gamma_d(A)\ne0\}\) exists, the least absolute coordinate
count is \(kc+1\). For every feasible \(m\) one may arrange
\(H^{[r]}/H\cong\Gamma_{\ceil{r/k}}(A)\) for \(2\le r\le m\).
Nonzero operations on \(A\) of unbounded arity preclude a realization on finitely many coordinates.
\end{theorem}
\begin{proof}
Saturation on the tests means \(D_E=A\). Given a shortest cover of
\(S\ne\varnothing\) of length \(d\), assign the inputs of any
operation of arity \(t\ge d\) to the covering tests, using each test
at least once. Equation~\eqref{eq:lin} puts its image in \(D_S\).
Taking sums gives the claimed lower bound, in particular the necessary
vanishing at \(I\). Conversely \eqref{eq:insert} and subadditivity
of \(v\) verify \eqref{eq:lin} for the proposed minimum. Apply
Theorem~\ref{thm:lin}. For \(K_J=\ker(\pi_J|_P)\), the intersection
of \(H+K_J\) over \(J\in\T\) maps to
\(\bigcap_J D_J\), since each summand \(H+K_J\) is a full inverse
image. Finish as in Theorem~\ref{thm:cover}.
\end{proof}

\begin{corollary}[All ideal filtrations]\label{cor:linchain}
For \(2\le k<m\) a chain of ideals \(A=F_k\supseteq\cdots\supseteq
F_m=0\) occurs as \((H^{[r]}/H)_{r=k}^m\), with \(H\) an ideal of
\(H^{[k]}\), if and only if for all \(t\ge1\), \(p\in\PP(t)\) and
\(k\le r_j\le m\),
\[
 \theta_p(F_{r_1},\ldots,F_{r_t})
       \subseteq F_{\min(m,r_1+\cdots+r_t)} .
\]
\end{corollary}
\begin{proof}
A set of size \(\min(m,\sum r_j)\) is a union of sets of sizes
\(r_j\). Indeed, repeat a cyclic listing of its elements and split
the first \(\sum_j r_j\) positions into successive segments of
lengths \(r_j\). No segment repeats an element.
Intersect \eqref{eq:lin} over the resulting unions for necessity.
For sufficiency put \(D_S=F_{\max(k,|S|)}\) as in
Theorem~\ref{thm:chain} and use Theorem~\ref{thm:lin}.
\end{proof}

\subsection{Why the two diagram criteria agree}

In the ordinary ungraded setting include the vector space operations
in the signature. Write \(\alpha_U\) for congruence modulo an ideal
\(U\), so \(x\mathrel{\alpha_U}y\) means \(x-y\in U\).
Every congruence has this form. Its zero class is a subspace
by compatibility with the vector space operations, and an ideal by
multilinearity. Translation recovers all its other classes. The following computation uses the Bulatov commutator.
For related multilinear expansions of groups with bounded operation
arity see \cite[Lemma~4.9 and Theorem~4.10]{AMex}.

\begin{proposition}[Mixed ideals]\label{prop:mixed}
For ideals \(U_1,\ldots,U_d\) with \(d\ge1\), the zero class of
\([\alpha_{U_1},\ldots,\alpha_{U_d}]\) is
\begin{equation}\label{eq:mixed}
 \sum_{\substack{t\ge d\\p\in\PP(t)}}
 \theta_p\bigl(U_1\otimes\cdots\otimes U_d\otimes A^{\otimes(t-d)}\bigr).
\end{equation}
In particular the zero class of \(\chi_d(A)\) is \(\Gamma_d(A)\).
\end{proposition}
\begin{proof}
Fix a pure tensor in one summand. Switch the first \(d\) inputs
between zero and their chosen values on separate cube axes, leaving
the remaining inputs constant. The resulting operation vanishes off
the top. Its value there belongs to the zero class by
Lemma~\ref{lem:fork}. The zero class is a subspace, proving one inclusion.

For the reverse inclusion, take the alternating sum of a cube \(f\),
\[
 \partial f=\sum_{W\subseteq\{1,\ldots,d\}}(-1)^{d-|W|} f(W).
\]
Each elementary input has the form \(x+z_i u\) with \(u\in U_i\)
and \(z_i=\mathbf 1_{\{i\in W\}}\). Expand all sums using
multilinearity. Each term is the value of a composite operation on
constant leaves and chosen increments, multiplied by a product of
switches. Terms missing any axis cancel in \(\partial f\).
In a surviving term choose one increment for each axis. Substitution
gives a single operation on all leaves, and symmetry places the
selected increments first. All remaining leaves lie in \(A\), even
when an axis occurs repeatedly. Hence \(\partial f\) belongs to
\eqref{eq:mixed}. For a fork, the difference of the two alternating
sums is exactly the difference of the top values. Apply
Lemma~\ref{lem:fork} again. The calculation works in every characteristic.
\end{proof}

To deduce \eqref{eq:hclaw} from \eqref{eq:lin}, take \(U_j=D_{S_j}\)
and assign the empty support to every extra slot in \eqref{eq:mixed}. Conversely the summands with \(t=d\)
recover \eqref{eq:lin} from the higher commutator bound, with the
unary case supplied by ideal stability.

For nonunital associative algebras, \(\Gamma_d=A^d\). For Lie
algebras it is the \(d\)-th lower central term by the Jacobi
identity and left-normed brackets. In characteristic two one imposes
alternation for the ordinary Lie convention, which is preserved by
the construction inside a direct power. A nonzero associative
algebra with an identity cannot satisfy the vanishing test.
In Example~\ref{ex:four}, for \(n>2\) the multilinear operation
generates no nonzero binary operation in the reduced operad, yet
\(\Gamma_2=\cdots=\Gamma_n\ne0\). This is why
\eqref{eq:gamma} uses arities \emph{at least} \(d\).

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}